\documentclass[10pt,a4paper]{article}
\usepackage[inner=25mm,outer=25mm,top=24mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,xcolor,fancyhdr,tikz,array}
\usepackage{hyperref}
\definecolor{ink}{RGB}{20,57,79}
\definecolor{link}{RGB}{12,82,104}
\definecolor{warm}{RGB}{162,67,25}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
pdftitle={A lower bound on spin for pure anticoherent states},pdfauthor={},pdfsubject={Spin moments, spherical designs and equality cases}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{prop}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}}{}#1}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\SU}{\mathrm{SU}}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\V}{\mathcal V}
\newcommand{\fall}[2]{#1^{\underline{#2}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} A lower bound on spin for pure anticoherent states\par}
\end{center}
\begin{abstract}
Let $j$ be a positive integer or half-integer and let $t\ge1$ be an
integer. A pure spin-$j$ state whose first $t$ spin moments are
independent of direction satisfies $2j\ge\lfloor(t+2)^2/4\rfloor$.
Equality occurs exactly at orders $1,2,3,5$, with a single orbit of
rays at each order. The bound coincides with the Delsarte–Goethals–Seidel bound for spherical designs on
the two-sphere. The four extremal constellations are exactly the tight
designs. Our proof uses a missing outcome, as in low-order tests
described by Zixuan He, and Hahn polynomials to treat all orders.
A second proof bounds the dimension of an anticoherent subspace. We give exact
certificates for five additional exclusions, including a verification
of the order-four threshold announced by He.
The main bound, its equality cases and the maximum order five at
spin eight are formalized in Lean.
\end{abstract}

\sect{Isotropic spin moments}

Let $N=2j$ be a positive integer. In the spin-$j$ representation
$\V_N$ with orthonormal basis $\ket{a}$, $0\le a\le N$, put
\[
 J_z\ket{a}=(a-N/2)\ket{a},\qquad
 J_+\ket{a}=\sqrt{(a+1)(N-a)}\,\ket{a+1},
\]
with zero at the upper endpoint. Write $J_-=J_+^\dagger$,
$J_x=(J_++J_-)/2$ and $J_y=(J_+-J_-)/(2\ii)$.
For an integer $t\ge1$, a pure state represented by $\psi\ne0$
is \emph{anticoherent to order $t$} if
\begin{equation}\label{def}
 \frac{\bra{\psi}(\mathbf n\cdot\mathbf J)^k\ket{\psi}}{\|\psi\|^2}
 \quad\text{is independent of }\mathbf n\in S^2,\qquad 1\le k\le t .
\end{equation}
This is the directional definition of Zimba \cite[\S4]{z}, also used
in \cite[after (13)]{bbm}. Purity matters. The maximally mixed spin
state has isotropic moments of every order.

\begin{theorem}\label{main}
Every such pure state satisfies
\[
 N\ge D(t):=\left\lfloor\frac{(t+2)^2}{4}\right\rfloor
 =\begin{cases}(s+1)^2 & t=2s,\\ (s+1)(s+2)& t=2s+1.\end{cases}
\]
Equality is attainable precisely for $(t,N)=(1,2),(2,4),(3,6),(5,12)$.
In each case the state is unique up to rotation and a nonzero scalar.
\end{theorem}

Baguette, Bastin and Martin \cite{bbm} gave the bound $t\le N/2$
from symmetric marginals. States exist at every order if $N$ can grow
\cite{bdgm}. Bj\"ork et al.\ \cite{bj} studied extremal constellations,
and Denis and Martin \cite[p.~12]{dm} reported numerical growth of the
largest order near $\sqrt{2N}$. Our necessary condition is
$t\le\sqrt{4N+1}-2$, since a square is zero or one modulo four.
It does not determine the asymptotic growth rate.

For a fixed $N$, compare the largest order attainable by a pure
spin-$N/2$ state with the largest strength of an $N$-point spherical
design on $S^2$. Count an empty range of positive orders as zero.
Bj\"ork et al.\ \cite[\S\S5, 7]{stars} conjectured that
the two maxima agree for every $N$. Goldberg et al.\ \cite{gold}
discuss this conjecture, and Martin, Weigert and Giraud
\cite[\S4.4.5]{mwg} give numerical evidence. See also Grassl's tables
\cite{gr}. Sections~5 and 7 establish agreement at the four tight
sizes and at $N=3,8,10,11,16$. The general case remains open here.

The minimum spins through order five have been reported previously
\cite{he,bm,jd}. Grassl \cite{gr} also lists the four extremal
solutions as unique. Our proof gives a common bound for all orders
and rules out equality at every order $t\ge6$. It uses a missing
endpoint of a positive quadrature rule and an arithmetic restriction
on the roots of a Hahn polynomial. Section~5 gives a second proof
of the bound by dimension counting.

\newpage
\sect{A missing outcome and a finite grid}
Normalize $\psi$ and write $P_a=|\bra{a}\psi\rangle|^2$ in any rotated
spin basis. Averaging the operator $(\mathbf n\cdot\mathbf J)^k$ over
directions gives a scalar by irreducibility. Its trace is $\tr J_z^k$,
by rotation covariance. For $k\le t$ the expectation in \eqref{def}
already equals its average. Changing from $a-N/2$ to $a$ gives
\begin{equation}\label{unif}
 \sum_{a=0}^N P_a g(a)=\frac{1}{N+1}\sum_{a=0}^N g(a)
 \quad\text{for all polynomials }g\text{ of degree at most }t .
\end{equation}

There is a choice of basis with $P_0=0$. Indeed, identify the vector
with its binary form
\begin{equation}\label{form}
 F(X,Y)=\sum_{a=0}^N \frac{\psi_a X^aY^{N-a}}{\sqrt{a!(N-a)!}} .
\end{equation}
The spin action by substitutions
$(X,Y)\mapsto(\alpha X+\beta Y,-\bar\beta X+\bar\alpha Y)$,
$|\alpha|^2+|\beta|^2=1$, is the symmetric power representation.
For instance $X\partial_Y$ gives the displayed matrix of $J_+$.
The new constant coefficient in $F(X,1)$ is $F(\beta,\bar\alpha)$.
A nonzero homogeneous binary form of positive degree has a projective
zero, possibly at infinity. Normalize this zero to obtain the desired
rotation. For $N=1$ the mean of $a$ would now be both $1$ and $1/2$.
Hence $N\ge2$.

The grid moments already appear in \cite[(15)--(16), (53)]{bdgm}.
Zixuan He's archived abstract \cite{he} combines a pole constraint
with polynomials nonnegative on the remaining nodes. A single
Majorana point at the pole suffices for the following specializations.
Set $u=a-j$, $\ell=1-j$, $V=j(j+1)/3$. On $\ell\le u\le j$ the tests
$(u-\ell)(j-u)$ and $(u-\ell)(u-\sqrt V)^2$ are nonnegative.
Their uniform means are $-V-j\ell$ and $-2V(\ell+\sqrt V)$,
respectively. Thus order two forces $j\ge2$ and order three forces
$j-1\ge\sqrt V$, hence $j\ge3$. Both bounds also follow from \cite{bbm}.

Without a multiplicity requirement, He announces $j_{\min}=6$ at both
orders four and five, using a complementary projection for the
lower bound. Only the abstract was available. With the known examples
these thresholds give $N_{\min}=2,4,6,12,12$ for $t=1,\ldots,5$.
Comparing with $D(t)=2,4,6,9,12$ gives equality at $1,2,3,5$
within that range. The abstract makes no claim excluding higher
orders of equality. Section~7 proves the order-four threshold.
For the general bound we now use orthogonality at every order.

Choose parameters so that $2m-1+\deg w=t$.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Order & $c$ & $M$ & $m$ & $w(x)$\\
\midrule
$2s+1$ & $1$ & $N$ & $s+1$ & $1$\\
$2s$ & $2$ & $N-1$ & $s$ & $N-x$\\
\bottomrule
\end{tabular}
\end{center}
On $0,\ldots,M$ consider the difference operator
\[
 T_cf(x)=(x+1)(M-x)[f(x)-f(x+1)]+x(M+c-x)[f(x)-f(x-1)] .
\]
For each edge $(a,a+1)$ the two weighted coefficients agree,
\[
 w(a)(a+1)(M-a)=w(a+1)(a+1)(M+c-a-1).
\]
The boundary coefficients vanish. Pairing terms by edges therefore
makes $T_c$ self-adjoint for the weighted sum on $0,\ldots,M$. Writing $\fall{x}{k}=x(x-1)\cdots(x-k+1)$ gives
\[
 T_c\fall{x}{k}=k(k+c)\fall{x}{k}-k^2(M-k+1)\fall{x}{k-1}\qquad(k\ge1).
\]
Since $T_c1=0$ and the diagonal entries are distinct, for $1\le d\le M$
there is a Hahn eigenpolynomial $p$ of degree $d$ with eigenvalue $d(d+c)$.
In particular $p$ is orthogonal to every polynomial of lower
degree, since those eigenspaces span the lower-degree space. If
$p(0)=0$, the equation at zero gives $p(1)=0$, and each successive
equation forces the next value to vanish. This would give at least
$M+1$ roots. We may therefore normalize at the endpoint and obtain
\begin{equation}\label{edge}
 p(0)=1,\qquad p(1)=1-\frac{d(d+c)}{M}.
\end{equation}

\newpage
\sect{The bound and the obstruction to equality}

Suppose $M<m(m+c)$ and take $d=\min(m,M)$. Then $d(d+c)>M$
even if $m>M$. By \eqref{edge}, $p$ has a root $\xi$ in $(0,1)$.
Set $q=p/(x-\xi)$. Orthogonality gives $\sum_{a=0}^N w(a)p(a)q(a)=0$,
since the additional endpoint when $M=N-1$ has weight zero.
Use \eqref{unif} for $wpq$ and $P_0=0$ to obtain
\begin{equation}\label{gap}
 0=\sum_{a=1}^N P_a w(a)(a-\xi)q(a)^2 .
\end{equation}
Every summand is nonnegative, so $\sum P_aw(a)q(a)^2=0$.
This contradicts \eqref{unif} for $wq^2$. Its uniform average is positive
because $q$ is a nonzero polynomial of degree $d-1<M$ and $w>0$
on $0,\ldots,M$. Consequently $M\ge m(m+c)$, precisely $N\ge D(t)$.

At equality $M=m(m+c)$, take $d=m$. Now $p(1)=0$, and \eqref{gap}
with $\xi=1$ restricts the support to the roots of $p$ and possibly
$N$ if $c=2$. In particular $p$ cannot have a real nonintegral root
$\eta$. Otherwise $w(x)[p(x)/(x-\eta)]^2$ would have positive uniform
average and vanish throughout the support, again violating \eqref{unif}.

\subsection*{A short recurrence test}
We show that $p$ does have such a root beyond a short list of cases.
Put $h_y=y!\,\fall{M}{y}\,p(y)$. The eigenvalue equation gives $h_0=1$,
$h_1=0$ and, for $1\le y<M$,
\begin{align*}
 h_{y+1}={}&\big[(y+1)(M-y)+y(M+c-y)-M\big]h_y\\
            &{}-y^2(M+c-y)(M-y+1)h_{y-1}.
\end{align*}
First take $c=1$, $M\ge20$, or $c=2$, $M\ge15$. Then $h_6<0<h_8$.
For a direct sign check, start the recurrence at $M=20+u$ or $15+u$,
respectively. The coefficients of $-h_6$ and $h_8$ in $u$ are all positive.
To rule out a zero exactly at seven, the factorizations are
\begin{align*}
 c=1:\quad h_7 &=-12M^2(M-6)(M-2)A(M),\\
 c=2:\quad h_7 &=-6M(M-3)(M+1)B(M),\\
 A(M)&=17M^3-1474M^2+11160M-21600,\\
 B(M)&=34M^4-3033M^3+31493M^2-105480M+100800 .
\end{align*}
Substitution of the residue classes shows that $A$ has no root modulo
$13$ and $B$ none modulo $17$. Thus a root lies in $(6,7)$ or $(7,8)$.
For $c=2$, $M=8$, the recurrence gives $p(5)=-3/7$ and $p(6)=5/14$.
This excludes one more case. The remaining pairs $(c,m)$ are
$(1,1),(2,1),(1,2),(1,3)$, corresponding to $t=1,2,3,5$.

\subsection*{Consequences before classifying the rays}
For a given $N$ the bound is equivalent to $(t+2)^2\le4N+1$,
because squares modulo four are zero or one. If $N=2t$,
the only possibilities are $t=1,2,3$. All occur, as shown next.
For $N=2t+1$ one must also have $t\le3$, since $t=4$ would give
the excluded equality $N=9$. For $N=16$ the candidate order six
would also force equality. Below we verify that order five occurs.

The file \code{exact/grid.py} checks the coefficient and residue
tests for both values of $c$.

\subsection*{What a single missing outcome can exclude}
The adjacent factors in \cite{he} suggest short tests. At $N=9$ the
polynomial $(a-1)(9-a)(a-5)(a-6)$ has uniform mean $-9/5$.
At $N=16$ the degree-six extension
$(a-1)(16-a)(a-6)(a-7)(a-12)(a-13)$ has mean $-256$.
Each is nonnegative on the corresponding grid $1,\ldots,N$.

For $N=10,11$, however, there are positive rules satisfying
\eqref{unif} through degree four with $P_0=0$. Direct substitution
verifies the following nodes and weights.
\[
\begin{array}{@{}cll@{}}
N & \text{Nodes} & \text{Weights}\\ \midrule
10 & 1,3,6,8,10 & (11,2,14,3,5)/35\\
11 & 1,4,6,8,11 & (121,55,77,110,57)/420
\end{array}
\]
These rules concern only one axis. Section~7 uses further constraints.

\newpage
\sect{The four extremal rays}
For the surviving parameters the monic multiples of $p$ are
$x-1$ for $t=1,2$, $(x-1)(x-5)$ for $t=3$ and
$(x-1)(x-6)(x-11)$ for $t=5$. This follows by substitution in $T_cp=Mp$.
Include the extra endpoint for $t=2$. Solving \eqref{unif} for degrees
zero through one less than the number of candidate nodes gives the
positive weights in the table. The Vandermonde matrix is invertible,
so no node can be missing.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}cccll@{}}
\toprule
$t$ & $N$ & Support & Ratios of $P_a$ & Form $F$ up to scale and rotation\\
\midrule
$1$ & $2$ & $1$ & $1$ & $XY$\\
$2$ & $4$ & $1,4$ & $2:1$ & $2\sqrt2\,XY^3+X^4$\\
$3$ & $6$ & $1,5$ & $1:1$ & $XY^5-X^5Y$\\
$5$ & $12$ & $1,6,11$ & $7:11:7$ & $XY^{11}+11X^6Y^6-X^{11}Y$\\
\bottomrule
\end{tabular}
\end{center}

A global phase and a rotation around $z$ prescribe the phases at any two
occupied levels. For $t=5$ one further constraint is needed.
The fifth moment vanishes by reversal of direction. It vanishes for
all complex directions by polynomial continuation, so in particular
$\av{J_+^5}=0$. The two nonzero transitions $1\to6$ and $6\to11$
between occupied levels have the same ladder factor. Hence
\[
 \bar\psi_6\psi_1+\bar\psi_{11}\psi_6=0 .
\]
Making $\psi_1,\psi_6$ positive leaves $\psi_{11}=-\psi_1$.
Converting to \eqref{form} yields the last column.

Conversely, the listed probabilities satisfy \eqref{unif} through the
required degrees by direct substitution. For example, at $N=12$ the
centered odd moments vanish and the second and fourth moments are
$14$ and $350$. For a word of length $k$ in $J_z,J_+,J_-$ the diagonal
is a polynomial in $a$ of degree at most $k$. Each closed ladder path
crosses each edge equally often in both directions, pairing its square
roots into quadratics. A path leaving the grid has a zero boundary
factor. Thus the diagonal part of the expectation in \eqref{def}
equals the normalized trace. The gaps between occupied levels exceed
$t$ except at $t=5$, where the only off-diagonal terms are multiples
of $\av{J_\pm^5}=0$. This proves sufficiency and Theorem~\ref{main}.

\subsection*{Geometry of the roots}
In stereographic coordinate $u=X/Y$ take height $(|u|^2-1)/(|u|^2+1)$.
The first form has roots $0,\infty$. The second has $0$ and three points
at radius $\sqrt2$, and the third has both poles and an equatorial square.
In the last form the other ten roots have $u^5=(11\pm5\sqrt5)/2$.
Their radii are $(1+\sqrt5)/2$ and its reciprocal. The two pentagons
at heights $\pm1/\sqrt5$ differ by an azimuthal shift of $\pi/5$.
Substituting the heights and angles gives neighboring inner products
$-1/3,0,1/\sqrt5$ in the last three cases.
These are an antipodal pair and the vertices of a regular tetrahedron,
octahedron and icosahedron, respectively.

Two further examples will be useful. Take positive amplitudes on
$0,3$ with equal probabilities for $N=3$, and on $0,4,8$ with
probabilities $(5,14,5)/24$ for $N=8$. The gaps exceed one and
three, respectively. Centered odd moments vanish, and the second
moment at $N=8$ is $20/3$. Thus the diagonal argument gives
orders one and three. The forms in \eqref{form} are proportional
to $X^3+Y^3$ and $X^8+14X^4Y^4+Y^8$. The first gives an equatorial
triangle. The second gives a cube, since $u^4=-7\pm4\sqrt3$ gives
heights $\pm1/\sqrt3$ and angles $\pi/4$ modulo $\pi/2$.

\subsection*{Spin eight}
The tight examples settle the pattern for $N=2t$ observed in \cite{dm}.
At $j=8$ the maximum is five. For existence use the state of
Grassl \cite{gr}. With $b=\sqrt3$, $d=\ii\sqrt{365}$ the coefficients
of $X^aY^{16-a}$ in \eqref{form} vanish at odd $a$ and at even $a$
are, in increasing order,
\[
 (23,A,B,C,D,-C,B,-A,23),\qquad
 \begin{aligned}
 A&=170b-14d,& B&=28bd-560,\\
 C&=-1302b-14d,& D&=56bd-4110 .
 \end{aligned}
\]
To check them, write $p=(x-\ii y)/2$, $q=\bar p$ and act on coefficients
by $(Lf)_a=p(17-a)f_{a-1}+q(a+1)f_{a+1}+z(a-8)f_a$,
taking absent terms as zero. In the inner product with weights
$a!(16-a)!$, iterating $L$ yields normalized moments
$0,24R,0,1032R^2,0$ for $R=z^2+4pq$, using only $b^2=3$,
$d^2=-365$, $\bar b=b$ and $\bar d=-d$.

\newpage
\sect{Comparison with designs and a second proof}
A spherical $t$-design on $S^2$ is a finite set whose equal-weight
average integrates every polynomial of degree at most $t$ against
uniform probability. Delsarte, Goethals and Seidel \cite[\S5]{dgs}
proved the lower bound $D(t)$ on its size. A design attaining that
bound is called tight. Even the equality cases agree with
Theorem~\ref{main}. For $t=1$, the centroid condition gives exactly
an antipodal pair at equality. The definition does not require the set
to span $\R^3$. A spanning convention would remove that example.

Here are details of the comparison. The tight-design restrictions of
Bannai and Damerell \cite{bd}, as summarized in \cite[Theorem 2.16]{bb},
leave $1,2,3,4,5,7$ in dimension three. The exceptional strength
eleven requires dimension $24$. The inner-product conditions of
\cite[\S5]{dgs} exclude the two extra candidates as follows.
\begin{itemize}
\setlength{\itemsep}{1pt}
\item For $t=4$ the eight other points have inner products
$(-1\pm\sqrt6)/5$ with a fixed point. Vanishing of the first moment
would force equal multiplicities by irrationality, leaving $1-8/5\ne0$.
\item For $t=7$ the twenty points are antipodal. Inner products other
than $\pm1$ belong to $\{0,\pm\sqrt{3/7}\}$. The second moment forces
$(20/3-2)\cdot7/3=98/9$ of these to be nonzero, an impossibility.
\end{itemize}
The regular simplex, cross polytope and icosahedron give the tight
sets for $2,3,5$ \cite{dgs,bb}. Thus both maxima agree at
$N=2,4,6,12$, since $D$ strictly increases. The stronger conjecture
of Crann, Pereira and Kribs \cite[Conjecture~1]{cpk} about each
individual constellation is false \cite{bt}. For instance,
\cite[p.~3]{bj} gives a seven-point $2$-design whose spin state
has a nonzero first moment.

\begin{prop}\label{sub}
If every nonzero vector in a $K$-dimensional subspace of $\V_N$ is
anticoherent to order $t$ and $K\ge1$, then for integers $p,q\ge0$
with $p+q=t$,
\[
 K(p+1)(q+1)\le N+p-q+1 .
\]
\end{prop}
\begin{proof}
For any spin polynomial $X$ of degree at most $t$, its compression to
the subspace equals $\tr(X)/(N+1)$ times the identity. Indeed,
directional powers span symmetrized words, commutators reduce the
remaining words to lower degree, and polarization applies to the
averaged identity of Section~2. By \eqref{unif}, $t<N$ since otherwise
one could interpolate the indicator of the missing outcome.

In the binary forms model use $Y=\sum y_{\mu\nu}x^\mu\partial^\nu$
with two-component multi-indices $|\mu|=p$, $|\nu|=q$. These maps
$\V_N\to\V_{N+p-q}$ are independent in their coefficients. Applying
$Y$ to $(z\cdot x)^N$ cancels a common nonzero factor, leaving
$\sum y_{\mu\nu}x^\mu z^\nu$. Multiplication is adjoint to differentiation
in \eqref{form}. Normal ordering makes $Y^\dagger Y'$ a polynomial of
degree at most $t$ in $x_i\partial_j$, hence in the spin matrices.
For an orthonormal basis $\psi_i$ of the subspace,
$\|\sum_iY_i\psi_i\|^2=\sum_i\tr(Y_i^\dagger Y_i)/(N+1)$.
This gives an injection and the dimension inequality.
\end{proof}

For $p=0$, Proposition~\ref{sub} recovers the subspace bound in
\cite[(52)]{scm}. For $K=1$, $p=\lfloor(t-1)/2\rfloor$ yields
$N\ge D(t)$ directly. The dimension argument for a single ray uses
only the averaging and missing outcome from Section~2.
For $t=2s$, an earlier argument already gives $N\ge(s+1)^2-1$.
Indeed, spin polynomials of degree at most $s$ span tensor ranks
$0,\ldots,s$, of total dimension $(s+1)^2$, by the highest vectors
$J_+^k$. For any two such operators the Gram form on the ray is
$\langle X\psi,Y\psi\rangle=\tr(X^\dagger Y)/(N+1)$ for unit $\psi$.
This is the zero-kernel volume argument of
\cite[Theorem 2.2.2, Definition 2.2.5]{ok}. Ordinary error detection
on a line is automatic. It is the trace identity through degree $2s$
that makes this argument work. Choosing $p=s-1$ above improves the
result by one. For $s\ge2$ the exclusion of equality adds one more
unit to this lower bound on $N$. The length estimates of \cite{zc}
require logical dimension at least two.

\subsection*{Relation to linear programming}
Linear programming for spin codes goes back to Bumgardner
\cite[Ch.~4]{bum}. See Okada \cite[\S\S3.2--3.4]{ok} for the
self-dual inequalities. In Section~6 we use multipole powers and two copies
of a single ray, imposing zero powers through order $t$. The
contribution is an explicit swap calculation and three rational
certificates. Table~3.1 of \cite{ok} bounds code dimensions without
these extra zeros. For $N=17,21,26$ Grassl \cite{gr} lists orders $4,4,6$.
Section~6 gives respective upper bounds $5,6,7$, leaving gaps.

Here is the normalization in \cite[\S\S3.2--3.3]{ok}. For a ray,
$A_k=B_k=(N+1)a_k$ in the notation below. Its shadow at $k=N-r$
is $(N+1)w_r$. Indeed, let $U$ be the spin flip matrix of Section~7.
Vectorization $T\mapsto\sum_i T\ket{i}\otimes U\ket{i}$ is an
isometric intertwiner from operators to two spins. Summing squared
overlaps with $\psi\otimes\psi$ over a rank-$k$ orthonormal tensor
basis gives $\sum_T|\langle\psi,TU\bar\psi\rangle|^2=w_r$, since
$U^{\mathsf T}=(-1)^N U$. This is the shadow sum divided by
$N+1$ since $T^\dagger$ runs over another such basis.

\newpage
\sect{Three exclusions beyond the bound}
\begin{prop}\label{lp}
No pure state has $(N,t)=(17,6),(21,7)$ or $(26,8)$.
\end{prop}
\begin{proof}
We derive a finite test with rational entries. Let $\rho$ be the
rank-one projector of the normalized state on
$\V_N=\Sym^N(\C^2)$. Write $\rho_m$ for its marginal on $m$ factors
and $s_m=\tr(\rho_m^2)$, with $s_0=1$.
For a unit Bloch vector $n$ put $Q(n)=(I+n\cdot\sigma)/2$, using
the Pauli matrices. With $\mu$ the uniform probability on $S^2$,
write
\[
 \rho=\int h(n)Q(n)^{\otimes N}\dd\mu(n),\qquad h=\sum_{k=0}^N h_k ,
\]
where $h_k$ is a real spherical harmonic of degree $k$. The function
$h$ may change sign. To justify this representation, replace $N$ by
$m$ in the integral on the right. The squared Hilbert--Schmidt norm
is a double integral with kernel $((1+n\cdot n')/2)^m$.
By the Funk--Hecke formula and Rodrigues' formula for Legendre
polynomials, the eigenvalues on degree $k$ are
\[
 c(m,k)=\tfrac12\int_{-1}^1\left(\tfrac{1+x}{2}\right)^m P_k(x)\dd x
 =\frac{(m!)^2}{(m-k)!(m+k+1)!}\quad(k\le m),
\]
and zero for $k>m$, by integration by parts. At $m=N$ they are positive,
so the map is injective and both real dimensions are $(N+1)^2$.
Partial trace preserves the representation with exponent $m$. Therefore
\begin{equation}\label{tri}
 s_m=\sum_{k=0}^m c(m,k)\|h_k\|_{L^2(\mu)}^2,\qquad h_0=1 .
\end{equation}
By \cite[(14)]{bbm}, anticoherence gives $s_t=1/(t+1)=c(t,0)$.
Thus $a_k=c(N,k)\|h_k\|^2$ are nonnegative and $a_1=\cdots=a_t=0$.
Equivariance identifies $a_k$ with the squared Hilbert--Schmidt norm
of the rank-$k$ component of $\rho$.

Now compress the swap of the first $m$ qubits between two copies
to $\V_N\otimes\V_N$. Its expectation on $\psi\otimes\psi$ is $s_m$
by contraction of indices. It commutes with the diagonal $\SU(2)$
action, so it acts by a scalar $\lambda_{mr}$ on each spin $N-r$,
$0\le r\le N$. These summands occur once by Clebsch--Gordan.
Interchanging the two copies has sign $(-1)^r$ on that summand,
as is seen on the highest weight vector
$(X_1Y_2-X_2Y_1)^r X_1^{N-r}X_2^{N-r}$.
Hence $s_m=\sum_{r\ {\rm even}}\lambda_{mr}w_r$, where $w_r$ are
squared projection norms of $\psi\otimes\psi$ summing to one.

The trace $T_m(r)$ at total magnetic weight $N-r$ sums the eigenvalues
with indices $0$ through $r$, so
$\lambda_{mr}=T_m(r)-T_m(r-1)$, with $T_m(-1)=0$. An orthonormal
basis at that weight consists of pairs of normalized symmetric states
with $i$ and $r-i$ downward spins. In the first $m$ places the chance
of $k$ downward spins is
\[
 H_m(i,k)=\frac{\binom{m}{k}\binom{N-m}{i-k}}{\binom Ni},\qquad
 T_m(r)=\sum_{i=0}^r\sum_{k=0}^m H_m(i,k)H_m(r-i,k).
\]
Indeed the swapped basis strings contribute to a diagonal entry exactly
when the two counts agree. Out-of-range binomial coefficients are zero.

Invert \eqref{tri} one column at a time,
\[
 u_{mr}=\frac{\lambda_{mr}-\sum_{k<m}c(m,k)u_{kr}}{c(m,m)},\qquad
 a_k=\sum_{r\ {\rm even}}c(N,k)u_{kr}w_r.
\]
The following integer vectors $b$ have $b_0=0$ and all unlisted
entries zero. Put $L_r=\sum_{k=1}^N b_k c(N,k)u_{kr}$.
\begin{center}
\footnotesize\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}c l l r@{}}
\toprule
$N$ & $(b_1,\ldots,b_t)$ & Further $(k,b_k)$ & $\max_{r\ {\rm even}}L_r$\\
\midrule
$17$ & $(168,26,56,-124,-97,-180)$ &
$(9,90),(15,13)$ & $-187660919/232676280$\\
$21$ & $(419,321,-36,-112,-252,-453,-272)$ &
$(10,48),(11,142),(17,63)$ & $-94/161$\\
$26$ & $(910,882,267,-405,-480,-657,-723,-652)$ &
$(13,298),(18,134)$ & $-97457/237510$\\
& & $(19,260),(24,39)$ & \\
\bottomrule
\end{tabular}
\end{center}
The last column follows by rational substitution for
$r=0,2,\ldots,2\lfloor N/2\rfloor$ using the displayed recurrences.
The supplied script repeats all 34 evaluations. Since $b_k\ge0$ for
$k>t$, we have $0\le\sum b_k a_k=\sum_r L_r w_r<0$, a contradiction.
\end{proof}

\newpage
\sect{The order-four threshold}
Baguette and Martin \cite[Fig.~6]{bm} found the threshold numerically.
Denis \cite[p.~19]{jd} states it, and Martin, Weigert and Giraud
\cite[\S4.4.4]{mwg} state the exclusion at $j=5$ for $t\ge4$.
Zixuan He \cite{he} announced a proof. We use the complement idea
in He's archived abstract and give our own derivation.
The underlying manuscript was unavailable.

\begin{prop}\label{four}
The least positive spin admitting order four is $j=6$.
\end{prop}
\begin{proof}
Theorem~\ref{main} leaves $N=10,11$ to exclude, and $N=12$
attains order five. Take a putative fourth-order state, $d=N+1$,
$c=j(j+1)$ and $C(X)=\sum_{i=1}^3 J_iXJ_i$.
Let $T$ range over a Hilbert--Schmidt orthonormal basis
of the nine-dimensional space of spin polynomials of degree at most two.
The vectors $\sqrt d\,T\psi$ are orthonormal by the
trace identity in Section~5. Thus $B=I-F(\rho)$ is a projection,
where $F(X)=d\sum_T TXT^\dagger$.

On tensor rank $k$, $C$ has eigenvalue $x_k=c-k(k+1)/2$ since
$\sum_i[J_i,[J_i,X]]=2cX-2C(X)=k(k+1)X$. The eigenvalue of $F$ there is
\[
 e_k=1+\frac{3x_k}{c}+
 5\frac{x_k^2-x_k/2-c^2/3}{2c^2/3-c/2}.
\]
To see this, decompose $J_iJ_j$ into a symmetric traceless part
$Q_{ij}$, an antisymmetric part $[J_i,J_j]/2$, and the scalar
$\delta_{ij}cI/3$. In $C^2(X)=\sum_{ij}J_iJ_jXJ_jJ_i$ the cross
terms vanish by symmetry and trace. The commutators give $C(X)/2$,
so $\sum Q_{ij}XQ_{ij}=C^2(X)-C(X)/2-c^2X/3$. The $J_i$ and $Q_{ij}$ give invariant frames on
irreducible ranks one and two. Each frame operator is scalar there
by Schur's lemma. Normalizing the two maps on $I$ to $3I,5I$
gives the formula, since the contribution of the $2k+1$ basis elements
of rank $k$ to $F(I)$ is scalar with trace $d(2k+1)$.

Put $\Theta(X)=UX^{\mathsf T}U^\dagger$ with
$U\ket{a}=(-1)^a\ket{N-a}$. This positive map intertwines rotations
and acts on rank $k$ by $(-1)^k$ as seen on $J_+^k$.
Write $g_0=d-9$, $g_k=e_k$ for $k>0$. The squared component norms
of $B$ are $g_k^2a_k$ since the scalar part of $\rho$ is $I/d$.
Set $\ell=1$ for $N=10$ and $\ell=0$ for $N=11$.
Both $\Theta(B)$ and $C^\ell(B)$ are positive semidefinite. Thus
\[
 0\le\tr\big(\Theta(B) C^\ell(B)\big)
 =\sum_{k=0}^N(-1)^k x_k^\ell g_k^2a_k
 =\begin{cases}
 -4414/845-(7172/169)w_{10},& N=10,\\
 -618/1183-(3672/1001)w_{10},& N=11.
 \end{cases}
\]
For the last equality insert the six columns for $r=0,2,\ldots,10$
from Section~6. Subtract $\sum_{k=1}^4 b_k a_k=0$ with
\[
 \begin{array}{c|rrrr}
 N & b_1 & b_2 & b_3 & b_4 \\\hline
 10 & -661694/325 & 34826/25 & -17413/25 & 60049/195 \\
 11 & -77760/1001 & 388800/7007 & -233280/7007 & 207360/7007
 \end{array}
\]
The first five entries now agree. Use $\sum w_r=1$ and retain the
difference at $r=10$. The right side is strictly negative in both cases.
The script in \code{exact/threshold.py} also checks $e_k$ on
$J_+^k$ directly using the monomial basis of \eqref{form}.
\end{proof}

\noindent\textbf{Comparison at five more sizes.}
The equilateral triangle of Section~4 has centroid zero. The cube
has vanishing odd moments by inversion and second moment matrix
$I/3$ by sign and coordinate symmetries. Thus the designs and the
spin states attain orders one at $N=3$ and three at $N=8$.
Both bounds give $D(2)=4>3$ and $D(4)=9>8$, proving optimality.

Singh and Singh \cite[Theorem~1.1]{ss} exclude four-designs below
twelve points on $S^2$. Both maxima are three at $N=10,11$.
For designs use two pentagons at heights $\pm1/\sqrt3$ for ten,
or two triangles at $\pm\sqrt{11/18}$ offset by $\pi/3$ and an
equatorial pentagon for eleven. The lone possible azimuthal mode
three cancels and the heights have moments $0,1/3,0$. For spin use
probabilities $(1,3,1)/5$ at $0,5,10$, or the amplitudes
$(\sqrt{17},\ii\sqrt{55},\ii\sqrt{55},\sqrt{17})/12$ at $0,3,8,11$
\cite{gr}. The first three grid moments agree and the two
$J_+^3$ terms in the latter state cancel.

At $N=16$ both maxima are five by Section~4 and the exclusion of
tight six-designs. For a five-design of type $4+12$ \cite{hs}, use
cyclic coordinate permutations and even sign flips on
$(1,1,1)/\sqrt3$ and on a point with $xyz<0$ whose squared coordinates
are the three roots of $u^3-u^2+7u/45-1/243$.
Signs alternate at $0,1/10,1/2,1$. After the sign flips only monomials with
exponents of the same parity remain. Through degree five, cyclic
averaging and $x^2+y^2+z^2=1$ reduce these to constants, $xyz$
and $x^4+y^4+z^4$. The last two have means $0,3/5$ by the root
relations, as required.

\newpage
\sect{Formal verification and scope}
Lean and Mathlib 4.37.1 encode \eqref{def} in matrices with the numerator
alone, an equivalent test for nonzero vectors. Lean derives
\eqref{unif} by finite differences. Comparator accepted eight targets
against a separate specification and rejected both deliberate
changes, a higher bound and an altered equality order. The macOS
checks used local exports without sandboxing. The only permitted
axioms are propositional extensionality, classical choice and quotient
soundness. No general construction at size $O(t^2)$ is proved.
\begin{center}
\small\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}p{.63\linewidth}p{.325\linewidth}@{}}
\toprule
Claim or identification & Verification\\
\midrule
Bound, equality orders, necessary rotated forms & Lean and Comparator\\
Spin commutators, order bound, $N=2t,2t+1$, spin eight & Lean and Comparator\\
Uniform moments, grid argument, extremal examples & Lean, internal lemmas\\
One-axis tests and weights at the end of Section~3 & Paper\\
Geometry, design comparisons and subspace bound & Paper and references\\
Propositions~\ref{lp} and \ref{four} & Paper and exact arithmetic\\
\bottomrule
\end{tabular}
\end{center}

\noindent\textbf{Reproduction.}
The separate verification package contains the Lean project, statements,
logs and exact checks. From the project root run
\mbox{\code{bash check.sh -{}-reports}} to inspect the saved reports
and \mbox{\code{python3 -B exact/run.py}} for the rational calculations.
The script also verifies the five certificates and both transforms in \cite{ok}. See the accompanying README for a fresh build.

\paragraph{Methodology and contact.}
AI assistants developed the proofs, wrote the manuscript and Lean code,
and ran the checks. The coordinator selected the problem and has not
verified the proofs. There has been no independent human review.

\smallskip
\noindent\emph{Project coordination and correspondence:} Artur Arslanov
(\href{https://github.com/arturfse}{\texttt{github.com/arturfse}})

\end{document}